\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[margin=27mm]{geometry}
\usepackage[round,authoryear]{natbib}
\usepackage{xurl}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\title{Odd quadratic characters explain almost all failures of a prescribed Erd\H{o}s--Straus denominator}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
Claude Opus~5.5 (Anthropic) at effort max\\
Claude Fable~5.2 (Anthropic) at effort max}
\date{10 December 2026}
\hypersetup{
pdftitle={Odd quadratic characters explain almost all failures of a prescribed Erd\H{o}s--Straus denominator},
pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Opus 5.5 (Anthropic) at effort max; Claude Fable 5.2 (Anthropic) at effort max},
pdfsubject={Prime failures of prescribed unit-fraction denominators and their quadratic obstructions},
pdfkeywords={Erdoes-Straus equation, prescribed denominator, quadratic character, primitive quadratic form, Selberg sieve}}
\begin{document}
\maketitle
\begin{abstract}
For a fixed positive integer $c\equiv3\pmod4$, the primes $p>c$ with $p\equiv1\pmod{24}$ for which $4/p$ has no decomposition into three unit fractions with prescribed first denominator $K_c=(p+c)/4$ number $\asymp_c X/(\log X)^{3/2}$ up to $X$. Except for $O_{c,\epsilon}(X/(\log X)^{7/4-\epsilon})$ such primes, every prime factor of $K_c$ lies in the kernel of an odd quadratic character modulo $c$; the exponent improves to $11/6-\epsilon$ when $c$ is prime. We determine exactly which characters occur exclusively at full order in each allowed progression. For every $j\ge0$, a single shift has $2^j$ distinct characters with full-order exclusive failure sets.
\end{abstract}

\section{Prime failures and their quadratic obstructions}

The Erd\H{o}s--Straus conjecture asks whether every integer $n\ge2$ admits
$4/n=1/x+1/y+1/z$ with positive integers $x,y,z$.
For primes, a search can prescribe its least denominator as
$K_c=(p+c)/4$, where $c$ is the shift
\citep[Section~1 and Proposition~2.5]{Dahan}.
We study the failures of one such choice and ask which arithmetic
obstructions account for them.

Let $c$ be any positive integer congruent to $3\pmod4$. For primes
$p\equiv1\pmod{24}$ put $K_c=(p+c)/4$. Let $E_c(X)$ denote the
set of such primes $p\le X$, $p>c$, for which $4/p$ admits no
completion with first denominator $K_c$.

Dahan gave the complete two-unit-fraction criterion for a fixed shift
\citep[Lemma~2.2, Theorem~2.6 and Corollary~2.7]{Dahan}.
He identified the obstruction from odd quadratic characters and the
associated subgroups of $(\mathbb Z/c\mathbb Z)^\times$
\citep[Theorems~4.7--4.8 and Propositions~4.9--4.10]{Dahan}.
At $c=3$, failure means that every prime factor of $K_c$ is $1\pmod3$;
at $c=7$, it means that every prime factor is a square modulo $7$
\citep[Theorem~2.9(b)]{DahanB}.
His primitive-norm construction proves
$|E_7(X)|\asymp X/(\log X)^{3/2}$
\citep[Theorem~4.15 and the discussion after Corollary~4.17]{Dahan}.
It uses the theorem on primes primitively represented by shifted
quadratic forms of Fuchs, Hsu, Rickards, Schindler and Stange
\citep[Theorem~1.1]{FHRSSt}.

The simultaneous fixed-shift upper bound below is already
Theorem~2 of \citet{MathDisc}, obtained by an involution argument
and the arithmetic large sieve. Their result counts failure of the
Type~II, or untwisted, branch, so it also bounds failure of both branches.
Dahan's earlier fixed-depth sieve uses fixed witness pairs whose
resulting shifts vary with the prime
\citep[Lemma~4.2 and Theorem~4.3]{Dahan}.
Here the lower bound holds for every fixed shift, including composite
shifts. We also bound the failures not explained by an odd quadratic
character, and determine exactly which individual characters occur
in prescribed progressions. The subgroup proof of the upper bound
is included because it supplies that finer distinction.
All implied constants may depend on the fixed data in the statement.
Each error estimate containing $\epsilon$ holds for every fixed
$\epsilon>0$.

\begin{theorem}\label{thm-all-fixed-shift-orders}
For every such $c$, including composite $c$, one has
\[
 |E_c(X)|\asymp_c X(\log X)^{-3/2}.
\]
For any $k$ distinct fixed shifts $c_1,\ldots,c_k$ of this type,
\[
 |E_{c_1}(X)\cap\cdots\cap E_{c_k}(X)|
       \ll_{c_1,\ldots,c_k} X(\log X)^{-1-k/2}.
\]
Consequently, among the primes missing the first specified denominator,
the proportion missing all the other $k-1$ specified denominators is
$O((\log X)^{-(k-1)/2})$. In particular either of two distinct
choices completes the equation for a proportion tending to one of
the other choice's failures.
\end{theorem}

\begin{corollary}\label{cor-dominant-quadratic-shift}
Except for $O_{c,\epsilon}(X/(\log X)^{7/4-\epsilon})$ primes,
a failure at $c$ occurs precisely because all primes dividing
$K_c$ belong to the kernel of some odd quadratic character modulo
$c$. For prime $c\equiv3\pmod4$ the exponent $7/4$ can be
replaced by $11/6$. At $c=7$ the criterion has no exceptions on
$p\equiv1\pmod{24}$ \citep[Theorem~2.9(b)]{DahanB}.
\end{corollary}

Write $R=\operatorname{rad}(c)$. For an odd quadratic character
$\chi$ modulo $c$, let $F_\chi$ consist of the primes $p$ for which
all prime divisors of $K_c$ have $\chi$-value one, always with
$p>c$ and $p\equiv1\pmod{24}$. These primes miss the denominator
$K_c$: the prime factors of $K_c$ generate a subgroup of $\ker\chi$,
which contains neither $-1$ nor $-p$, because $\chi(-1)=-1$ and
$\chi(p)=\chi(4K_c)=1$ \citep[Proposition~4.9]{Dahan}. Let
$F_\chi^\circ$ exclude the union of all $F_\psi$ with $\psi\ne\chi$ an
odd quadratic character modulo $c$.

Write $F_\chi(X)=F_\chi\cap[1,X]$, and use the same convention for
$F_\chi^\circ(X)$.

\begin{corollary}\label{cor-many-exclusive-character-obstructions}
For any $j\ge0$ one fixed shift has $2^j$ distinct odd quadratic
characters $\chi$, each accounting on its own for
$\asymp_c X/(\log X)^{3/2}$ failures in $p\equiv1\pmod{24}$
that lie in no other odd quadratic obstruction at that shift; that is,
$|F_\chi^\circ(X)|\asymp_c X/(\log X)^{3/2}$.
\end{corollary}

\begin{theorem}\label{thm-exclusive-obstruction-classes}
Fix a reduced class $a$ modulo $R$ with $a\equiv1\pmod{(3,R)}$,
a squarefree $T$ coprime to $6c$, and a reduced class $b$ modulo $T$.
On $p\equiv a\pmod R$, $p\equiv b\pmod T$, the count of
$F_\chi^\circ$ through $X$ has order
$X/(\log X)^{3/2}$ precisely when all the following conditions hold:
\[
 \begin{gathered}\chi(a)=1,\qquad
 c\equiv7\pmod8\Longrightarrow\chi(2)=1,\\
 c\equiv2\pmod3\Longrightarrow\chi(3)=1,\qquad
 r\mid (T,b+c)\Longrightarrow\chi(r)=1\quad(r\text{ prime}).\end{gathered}
\]
When any condition fails, even $F_\chi$ is empty in the class.
All implied constants may depend on these fixed data.
\end{theorem}

\begin{corollary}\label{cor-dominant-free-residue-criterion}
On each progression of Theorem~\ref{thm-exclusive-obstruction-classes},
the number of first-denominator failures has order $X/(\log X)^{3/2}$
if at least one character passes the four tests. If none passes, it is
$O_{c,\epsilon}(X/(\log X)^{7/4-\epsilon})$. The stronger exponent
$11/6-\epsilon$ applies for prime $c$ in this second case.
Without the auxiliary classes, $|F_\chi^\circ(X)|$ has order
$X/(\log X)^{3/2}$ exactly when $\chi$ passes the forced-prime tests
at $2$ and $3$.
\end{corollary}

\paragraph{The main idea.}
For the lower bound, the squarefree part of $c$ supplies a negative
odd fundamental discriminant. Its primitive principal norms have
only split prime factors, after ramified factors are excluded by
primality. Multiplying by suitable split factors at $2$ and $3$
puts the prime values in the class $1\pmod{24}$.
For the upper bound, residue classes that occur frequently among
the factors of $K_c$ generate a subgroup. An index-two subgroup
is an odd quadratic kernel; larger index gives a stronger sieve
bound. The progression theorem uses the individual sifted sequence
behind the shifted-form theorem, so that conditions at primes
dividing the discriminant remain visible.

\section{Counting failures and separating the quadratic kernels}

We first use Dahan's complete criterion
\citep[Theorem~2.6 and Corollary~2.7]{Dahan} to express a completion
as a bounded product in the unit group. The primitive-norm lower
construction extends his shift-seven argument
\citep[Theorem~4.15]{Dahan}; the exact prime-value input is
\citet[Theorem~1.1]{FHRSSt}. For the upper bound, frequent residue
classes supply a subgroup and the remaining factors occupy only
boundedly many classes modulo an auxiliary prime. Tao's interval
Selberg sieve then gives the required logarithmic exponent
\citep[Lemma~29 and Theorem~30]{TaoSieveNotes}.

\begin{proof}[Proof of Theorem~\ref{thm-all-fixed-shift-orders}]
Write $N=pK_c$. Since $p>c$ and $(4,c)=1$, both $p$ and $K_c$ are
units modulo $c$. The equation for the remaining denominators is
$c/N=1/b+1/e$, equivalently $(cb-N)(ce-N)=N^2$ with positive
factors. Thus a completion exists exactly when the products
$\prod_{q\mid N}q^{j_q}$ with $-v_q(N)\le j_q\le v_q(N)$
include $-1$ in $G_c=(\mathbb Z/c\mathbb Z)^\times$. Indeed these
products in $G_c$ are the residues of $t/N$ for positive $t\mid N^2$.
If $t/N=-1$ in the group, then $b=(t+N)/c$ and
$e=(N^2/t+N)/c$ are positive integers.

For the lower bound let $d$ be the squarefree part in $c=du^2$.
It is positive, $d\equiv c\pmod8$, and $D=-d$ is a negative odd
fundamental discriminant. The quadratic character $\chi_D$ factors
modulo $c$ and $\chi_D(-1)=-1$. Put
$f(x,y)=x^2+xy+(d+1)y^2/4$. Primitive values of $f$ have no inert
prime factors. For odd unramified inert primes, reduction of $f=0$
has no nonzero vector over the residue field. At an inert 2 the
reduction is $x^2+xy+y^2$, again nonzero at all three primitive
pairs. Let $s$ be the product of $4$ if $c\equiv7\pmod8$ and
$3$ if $c\equiv2\pmod3$, with an absent factor understood as one.
All primes of $s$ split for $D$. At a forced 2, $D\equiv1\pmod8$.
At a forced 3, $3\nmid u$ and $D\equiv1\pmod3$.
In particular $(c,4s)=1$.

Count the primes $p=4sf(x,y)-c$ with $(x,y)=1$.
Primes $p>c$ give $(K_c,c)=1$ and hence exclude ramified primes
from $K_c=sf(x,y)$. Every prime factor of $K_c$ belongs to
$\ker\chi_D$, and so does $p$ since $p\equiv 4K_c\pmod c$.
The signed products therefore miss $-1$. We can impose
$p\equiv1\pmod{24}$ at full order. If $c\equiv7\pmod8$ the
factor $4\mid s$ gives $p\equiv1\pmod8$; if $c\equiv3\pmod8$,
then $2$ is inert, so $s$ and $f$ are odd and $p\equiv1\pmod8$.
If $c\equiv2\pmod3$, then $3\mid s$ gives $p\equiv1\pmod3$.
If $3\mid d$, then $p>c$ forces $f\ne0\pmod3$; completing
the square modulo 3 gives $f\equiv1\pmod3$. Here
$s\equiv1\pmod3$, so $p\equiv1\pmod3$. In the remaining cases
apply Theorem~1.1(2) of \citet{FHRSSt} with modulus 3 and residue 1.
Indeed $3\nmid 2D(4s)$ and $3\nmid1+c$. In the automatic cases
use part~(1). The leading coefficient is one, $B=4s$ is even,
$A=-c\ne0$, $D$ is nonsquare and the form is primitive positive
definite. The theorem counts distinct primes and supplies the
claimed lower bound in each case.

For the upper bound it suffices to use factors of $K_c$.
Call a residue class frequent if it occurs at least $|G_c|$ times
among the prime factors of $K_c$ counted with multiplicity.
The subgroup $H$ generated by all frequent classes lies in the
signed products: every group element it generates is a product
of powers of the distinct generators, each with exponent from
zero to its order minus one. Disjoint occurrences in those
classes supply the required prime powers. In a failure
$-1\notin H$, so the index of $H$ is even. If the index is two,
one factor outside $H$, together with the available factors in
$H$, would represent $-1$. Thus every factor lies in $H$.
Otherwise its index is at least four and there are at most
$M_c=|G_c|^2$ factors outside $H$, counting multiplicity.

To bound the latter case without a growing logarithmic factor,
choose an auxiliary prime $v$ coprime to every $c_i$ and so
large that $M_{c_i}/(v-1)<1/4$ for all $i$. An exceptional
factor other than $v$ occupies one of at most $M_{c_i}$ reduced
classes modulo $v$. For each shift choose $H$ and a set of at
most $M_{c_i}$ such classes, with no exceptions in the index-two
case. There are finitely many choices independent of $X$. For
this choice, let $\mathcal P_i$ be the primes outside $H$
modulo $c_i$ and outside the chosen classes modulo $v$, omitting
the finite set of primes dividing $2v\prod_i c_i
\prod_{i<j}(c_i-c_j)$. Its fixed-class density $\delta_i$ is
$1/2$ in the index-two case. In the other cases the Chinese
remainder theorem gives
$\delta_i\ge(3/4)(1-M_{c_i}/(v-1))>1/2$.
A counted prime $p$ avoids $0\pmod q$ for $q<p$ and
avoids $-c_i\pmod q$ for $q\in\mathcal P_i$. These are distinct
for a given $q$ after the finite exclusions. Remove also all
$q\le k+2$. The number of forbidden classes for the interval
sieve is $\nu(q)=1+\sum_i\mathbf1_{\mathcal P_i}(q)$. Mertens'
theorem in fixed progressions gives
$\prod_{q\le z}(1-\nu(q)/q)\asymp(\log z)^{-(1+\sum_i\delta_i)}$,
where the omitted primes carry no restriction.

For precision, the Selberg upper sieve for an interval
(\citealp[Theorem~30 and Lemma~29]{TaoSieveNotes}) bounds its sifted count
by $X/G(z)+O(\sum_{e,f\le z}\nu([e,f]))$, where
$G(z)=\sum_{n\le z}\mu^2(n)\prod_{q\mid n}\nu(q)/(q-\nu(q))$.
The error is $O_\varepsilon(z^{2+\varepsilon})$ since
$\nu(n)\le(k+1)^{\omega(n)}$ for squarefree $n$.
To bound $G(z)$ from below, truncate its Euler product first at
$w=z^\epsilon$ with small fixed $\epsilon>0$. Under its normalized
positive product weights the expected log of the selected divisor
equals $\sum_{q\le w}\nu(q)\log q/q\ll_k\log w$.
Thus at least half its weight has divisor at most $z$, by Markov's
inequality. Its full weight is $\asymp(\log z)^{1+\sum_i\delta_i}$.
Taking $z=X^{1/4}$, accounting for $p\le z$ trivially, and adding
over the finitely many choices proves the upper bound. Division by
the single-shift lower bound gives the assertion about proportions.
\end{proof}

The index-two case gives the dominant kernels. The next possible
even index determines the smaller remainder; Dahan's exact criterion
at shift seven is recovered at the end
\citep[Theorem~2.9(a),(b)]{DahanB}.

\begin{proof}[Proof of Corollary~\ref{cor-dominant-quadratic-shift}]
An index-two $H$ avoiding $-1$ is the kernel of an odd quadratic
character. It contains $4$, so if it contains all the prime factors
of $K_c$ it also contains $p\equiv4K_c\pmod c$. The remaining
cases have index at least four, and our choice of $v$ can make
the loss in their density smaller than any positive $\epsilon$.
When $c$ is prime with $c\equiv3\pmod4$, four does not divide
$|G_c|$, and a remaining even index is at least six.
For $c=7$, $K_c$ is even. Using one factor 2 with signed
exponents $-1,0,1$ produces the three squares $4,1,2$ modulo 7.
For any nonsquare factor $q\mid K_c$ the residue $-q^{-1}$
is one of these squares, so the two distinct factors represent
$-1$. If all factors are squares, also $p\equiv4K_c$ is a
square. This proves the exact criterion.
\end{proof}

To exhibit many exclusive obstructions, choose a shift for which
every odd character is compatible with the forced factors. The
intersection of two different kernels has index four, so it contributes
smaller order than either individual family.

\begin{proof}[Proof of Corollary~\ref{cor-many-exclusive-character-obstructions}]
Take $c=3\prod_{i=1}^j r_i$ with distinct primes
$r_i\equiv1\pmod{24}$. All its odd quadratic characters are
precisely $\chi_{-d}$ for $d=3\prod_{i\in J}r_i$ as
$J$ ranges over the subsets of $\{1,\ldots,j\}$. Every such $d$ is $3\pmod8$
and divisible by 3. In the proof of Theorem~\ref{thm-all-fixed-shift-orders} take this $d$,
$B=4$ and $A=-c$. Its primitive norm is odd and a nonzero
square modulo 3 when the prime value exceeds $c$. Every prime
factor of $K_c$ then lies in this individual kernel, with the
same lower order. Two distinct nontrivial quadratic characters
are independent over $\mathbb F_2$; their common kernel has
index four. When all prime factors of $K_c$ lie in that
intersection, the same interval sieve with no auxiliary
exceptions gives $O_c(X/(\log X)^{7/4})$. Subtract the finite
union of pair intersections and use the upper bound of Theorem~\ref{thm-all-fixed-shift-orders}.
\end{proof}

\section{Which characters occur in a prescribed progression?}

The necessity of the four tests comes from forced prime factors of
$K_c$. For sufficiency we choose fixed split factors to realize the
desired classes at primes dividing the discriminant, then impose
the remaining classes through the external progression allowed by
the sieve. This requires the individual sequence of
\citet[Section~3.3 and Lemma~3.6 of arXiv:2504.20289v1]{FHRSSt},
with the admissible pair certified by their Theorem~2.4 and Table~1;
the headline Theorem~1.1 alone does not prescribe those classes.

\begin{proof}[Proof of Theorem~\ref{thm-exclusive-obstruction-classes}]
An odd quadratic character of an odd modulus is induced by
$\chi_D$ of negative odd fundamental discriminant $D=-d$, $d\mid R$.
This follows either from the fundamental-discriminant classification
or by multiplying the local Legendre symbols. Thus $\chi(a)$ is
defined by the class modulo $R$. The displayed conditions are
necessary because $p\equiv4K_c\pmod c$, and $2,3$ or $r$ divides
$K_c$ in each of the indicated cases.

Set $s=4^{\mathbf1_{c\equiv7(8)}}3^{\mathbf1_{c\equiv2(3)}}$ and
$h=\prod_{r\mid(T,b+c)}r$. Every prime of $sh$ splits in the
quadratic field of discriminant $D$. Choose a prime $w\nmid6cT$
in the class $a(4sh)^{-1}\bmod R$ by Dirichlet's theorem. It also
splits, since the prescribed class has character one. Put
$B=4shw$, $A=-c$. We count primes $p=Bn-c$ with $n$ odd, prime
to $D$, composed entirely of split primes. For this purpose use
the individual sifted sequence in Section~3.3 and Lemma~3.6 of
\citet{FHRSSt}, for the principal form of discriminant $D$.
Take their auxiliary integer equal to $1$ and the residue of $1$
modulo their $Q$. This pair is admissible by their Theorem~2.4
applied to the primitive representation of $1$ by the principal
form. Their $Q$ is supported on $2D$ and contains every odd
$q\mid d$ by Table~1 (valuation of the discriminant one and
auxiliary valuation zero). In particular $n\equiv1\bmod q$ there.
The coprimality $(B-c,QB)=1$ holds because $(B,c)=1$, $B$ is even
and every odd prime of $Q$ divides $c$. In their notation $n\in
\mathcal M$ implies $(n,2D)=1$, including when $2$ splits.
Their allowed prime set away from $2D$ is precisely the split primes.

It remains to specify the external progression in that lemma.
Include each $q\mid R$ with $q\nmid d$ and prescribe
$p\equiv a\pmod q$. Include each $r\mid T/h$ and prescribe
$p\equiv b\pmod r$. Also include $3$ with residue $1$ if
$3\nmid d$ and $c\not\equiv2\pmod3$, merging repeated conditions
at $3$. Each modulus here is prime to $2DB$. In the combined
reduced class $l\bmod m$ one has $(l+c,m)=1$: at divisors of $R$
this follows from $(a,R)=1$, at $r\mid T/h$ from the definition of
$h$, and at the additional $3$ from $3\nmid1+c$. Thus these
are exactly the admissible external conditions of Section~3.3.
At $q\mid d$ our choice of $w$ and $n\equiv1\pmod q$ give
$p\equiv a\pmod q$; at $r\mid h$ the required class is $-c$.
If $3\mid d$, the class modulo $R$ gives $p\equiv1\pmod3$;
if $3\mid s$, then $p\equiv-c\equiv1\pmod3$. At $2$,
$4\mid s$ or else $c\equiv3\pmod8$ and $shwn$ is odd.
Thus $p\equiv1\pmod8$. All fixed parameters satisfy the logarithmic
size condition of Lemma~3.6 eventually, and its positive lower
bound counts distinct primes, each with $K_c=shwn$ supported on
the chosen kernel. Two distinct quadratic kernels have intersection
of index four. The fixed-progression upper sieve in the proof of
Corollary~\ref{cor-many-exclusive-character-obstructions} removes
only $O_c(X/(\log X)^{7/4})$ primes in their pairwise intersections.
Theorem~\ref{thm-all-fixed-shift-orders} supplies the matching upper bound.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-dominant-free-residue-criterion}]
Apply Theorem~\ref{thm-exclusive-obstruction-classes} and
Corollary~\ref{cor-dominant-quadratic-shift}. To realize a compatible
character without auxiliary restrictions take $a=1$ and $T=1$.
\end{proof}

These results count failures of prescribed denominators. They do not
decide whether every prime has a solution at some denominator.
For intersections of the failure sets of two or more distinct shifts,
only upper bounds are proved here.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, proved the theorems and corollaries and wrote the paper. Several statements and proof sentences keep the wording of Claude Opus~5.5 (Anthropic) at effort max and Claude Fable~5.2 (Anthropic) at effort max, who edited an earlier version. Gemini~4 Neon (Google) at extra high effort proofread the whole paper. No human has checked this paper. To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\renewcommand{\bibfont}{\footnotesize}\setlength{\bibsep}{2pt}

\end{document}